\documentclass[12pt,reqno]{amsart}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Largest Element Orders Do Not Characterize Finite Simple Groups},
 pdfauthor={Jinbao Li, Wujie Shi, Yong Yang}
}

\newcommand{\PSp}{\operatorname{PSp}}

\newcommand{\Sp}{\operatorname{Sp}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\title[]{Corrigendum to ``On the width of element order set of a finite group [Comm. Algebra 53(6) (2025) 2204-2212]''}

\author[J.~B. Li]{Jinbao Li}
\address{School  of Mathematics and Physics, Suqian University, Jiangsu 223800, P. R. China}
\email{leejinbao25@hotmail.com}

\author[W.~J.  Shi]{Wujie Shi}
\address{School of Mathematical Sciences, Suzhou University, Jiangsu 215006, P. R. China;  and School of Mathematics and Artificial Intelligence,  Chongqing University of Arts and Sciences, Chongqing 402160, P. R. China}
\email{shiwujie@outlook.com}

\author[Y. Yang]{Yong Yang}
\address{Department of Mathematics, Texas State University, San Marcos, TX 78666, USA}
\email{yang@txstate.edu}

\subjclass[2020]{20D05, 20D06}
\keywords{finite simple group; element order; symplectic group}

\begin{document}

\begin{abstract}
We correct an error in the classification of finite simple symplectic groups with element orders having at most two different primes in characteristic $2$. The main classification theorem remains valid after adding three missing simple groups to the list. 
\end{abstract}

\maketitle

\section{Correction of Theorem 1.2}
The set of element orders of a finite group $G$ is denoted by $\omega(G)$. Let $\mu(G)$ be the set of maximal elements of  $\omega(G)$  with respect to divisibility.  The original main Theorem 1.2 in \cite{LXXY} classifies nonabelian composition factors of  $G$ satisfying that every element order of $G$ has at most two distinct prime divisors. We revised the statement as follows.

\begin{theorem} 
Let $G$ be a finite group such that the order of every element is divisible by at most two distinct primes. Then the nonabelian composition factor of $G$ is isomorphic to one of the groups listed in (1)-(10 ) of  \cite[Theorem 1.2]{LXXY},  together with
\[
\operatorname{PSp}_4(4),\quad \operatorname{PSp}_4(8),\quad \operatorname{PSp}_6(2).
\]
\end{theorem}

The omission for  three  finite simple groups above comes from the Remark following Lemma~2.14 in \cite{LXXY}, where it was asserted
that $2(q^4-1)\in\omega({\rm Sp}_{2n}(q))$ for $n\ge 3$ and
$2(q^2-1)\in\omega({\rm \Sp}_4(q))$ for $q\ge 4$, $q$ even. Both assertions are false. 
For instance, neither ${\rm Sp}_6(2)$ nor ${\rm Sp}_4(4)$ contains an element of order~$30$. Hence  that Remark should be replaced by the following lemma. 

\begin{lemma}
Let $q$ be a power of $2$ and $n\ge 2$. Then every element order of
${\rm Sp}_{2n}(q)$ is divisible by at most two distinct primes if and only if
$(n,q)\in\{(2,2),(2,4),(2,8),(3,2)\}$.
\end{lemma}

\begin{proof}
For $q$ even, $\mu({\rm Sp}_4(q))=\{4,\ 2(q-1),\ 2(q+1),\ q^2-1,\ q^2+1\}$
(see~\cite{Butur}). Since $q\pm 1$ are odd and coprime, the condition holds for
${\rm Sp}_4(q)$ iff $q-1$ and $q+1$ are both prime powers and
$\omega(q^2+1)\le 2$. For $q=2^f$ the first requirement forces
$q\in\{2,4,8\}$ (if $2^f\pm1$ are both prime powers then $f\le 3$), and
$q^2+1=5,17,65=5\cdot 13$ respectively. 

If $n=3$ and $q\ge 4$, then
$\Sp_2(q)\times \Sp_2(q)\times \Sp_2(q) \le\Sp_6(q)$ implies that $\Sp_6(q)$ contains an element of order $2(q-1)(q+1)$, which has
three prime divisors. If $n=3$ and $q=2$, the element orders of $\Sp_6(2)$ are
$1,2,\dots,10,12,15$ by \cite{Atlas}. 

If $n\ge 4$, then $\Sp_{2n}(q)$ contains
$\Sp_6(q)$ for $q\ge 4$, and $\Sp_4(2)\times\Sp_4(2)\cong S_6\times S_6$, which
has an element of order $30$, for $q=2$.
\end{proof}

Since $\Sp_4(2)\cong S_6$ is not simple and $\Sp_4(2)'\cong A_6$ already appears
in item~(1) in \cite{LXXY}, the simple groups added are 
\begin{center}
 $\PSp_4(4)=\Sp_4(4)$,
$\PSp_4(8)=\Sp_4(8)$ and $\PSp_6(2)=\Sp_6(2)$.   
\end{center}

 Their element orders are
\begin{gather*}
\omega(\PSp_4(4))=\{1,2,3,4,5,6,10,15,17\}, \\
\omega(\PSp_6(2))=\{1,2, 3, 4, 5, 6, 7, 8, 9, 10,12,15\},\\
\mu(\PSp_4(8))=\{4,14,18,63,65\}.
\end{gather*}

Therefore, item~(7) of Theorem~1.2 in \cite{LXXY} should read as follows:

 (7) $\PSp_4(3)$, $\PSp_4(4)$, $\PSp_4(8)$, $\PSp_6(2)$,
$\Omega_7(3)$, $P\Omega_8^+(3)$, $G_2(2^2)$, $G_2(2^3)$, $G_2(3)$,
${}^3D_4(2)$, ${}^2F_4(2^3)$.

\section{Corrections to the list of \texorpdfstring{$B_2$}{B2} and \texorpdfstring{$B_4$}{B4}}

 At the end of Section~3 in \cite{LXXY},  based on  direct  calculations, the lists with some specific numbers were given from $B_1$ to $B_6$. 
  
 In the list of elements of $B_2$, the number $389$ should be deleted, since
$$(389+1)/2=195=3\cdot5\cdot13;$$ the values $149$, $223$, $269$, $289$ and $773$  should be added. 

The values $2^5$ and $2^7$ also belong to $B_4$.

\section*{Acknowledgements}

Li was funded by the Suqian Sci \&  Tech Program  (No. K202432).

\end{document}